\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period,justification=raggedright,singlelinecheck=false]{caption}
\pdftrailerid{}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Particle and contact thresholds for scalar gauge spectroscopy on banana graphs},pdfauthor={Mark Gladden - Astra 6.2},pdfsubject={Inverse spectroscopy of spin rotations on graphs},pdfkeywords={SU(2) connections, Hubbard contacts, inverse spectroscopy, quaternion Gram matrix, banana graphs}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Or}{\mathrm{O}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dd}{\mathrm{d}\Gamma}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\FF}{\mathbb F}
\newcommand{\imunit}{\mathrm{i}}
\newcommand{\wed}{\bigwedge\nolimits}

\begin{document}
\begin{center}
{\LARGE\bfseries Particle and contact thresholds for\\[2pt]
scalar gauge spectroscopy on banana graphs\par}
\vspace{7pt}{\large Mark Gladden - Astra 6.2\par}
\vspace{2pt}{\small EQP.ai research laboratory\par}
\end{center}
\begin{abstract}
Can static energy spectra distinguish a set of spin rotations from its mirror image? We consider spin-one-half fermions on four two-edge paths joining the same two hubs, with known hopping magnitudes and independently variable scalar site potentials. The one-particle data determine the Gram matrix of the route quaternions, leaving two gauge classes at full rank. Adding two-particle spectra does not distinguish them, even with independent on-site contacts of arbitrary strength. At uniform hopping, three-particle spectra with contacts on any two prescribed distinct sites resolve the ambiguity generically. One contact alone adds no information to the one-particle family on any finite graph, even if all fillings are observed. If a density interaction between two arms is also allowed, one hub contact suffices: a coefficient of the twelfth two-particle trace moment gives the signed four-volume once the Gram data are known. The combined one- and two-particle data then identify every gauge class for every fixed nonzero hopping assignment. We also identify the free pair propagator accessible on general graphs and give extensions to additional arms.
\end{abstract}
\section{The missing orientation}
Consider four parallel routes between two hubs. A particle can travel by any one of the routes, acquiring a rotation of its spin along the way. If one changes the local spin frames, the four rotations change together and no energy measurement records the change. There is a second operation that need not be a change of frame. Regard the four rotations as unit vectors in $\RR^4$ and reflect them in a hyperplane. All six mutual angles are preserved but the signed volume changes. Can a measurement that has no access to spin tell the difference?

The answer depends both on how many particles are present and on where they are allowed to interact. By a banana graph here we mean $K_{2,m}$: subdivide each of $m$ parallel edges once. The example has four arms. All labels and hopping magnitudes are known. An on-site potential moves both spin levels together. An on-site contact changes the energy only when both levels are occupied. In the language of the Hubbard model these are scalar potentials and independently labeled Hubbard couplings. We call particles at the same site a \emph{pair} or \emph{doublon}. All spectra below are exact energy multisets as functions of the allowed static controls.

\begin{theorem}[Thresholds on four arms]\label{th:main}
Consider the spin-$1/2$ fermion model on $K_{2,4}$ defined in Section~\ref{sec:model}.
\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item With arbitrary fixed nonzero hopping magnitudes, one-particle and two-particle spectra together, even with every contact available, determine precisely the Gram matrix of the four route quaternions. At rank four a Gram fiber contains two gauge orbits.
\item At uniform hopping, three-particle spectra with contacts at any two predetermined distinct sites, together with the one-particle data, determine the gauge orbit outside a proper real-algebraic set. One active contact at a time cannot do so, even with data at every filling.
\item With an additional, independently tunable density interaction between two prescribed distinct intermediate sites, one hub contact and the one- and two-particle spectra determine every gauge orbit at every fixed nonzero hopping assignment.
\end{enumerate}
\end{theorem}

The first assertion rests on a cancellation in the propagator between two on-site pairs. The determinant of each spin block of a real one-body spectral function is reflection invariant, although its quaternion entries need not be. In the three-particle sector a spectator spin remains when a pair forms. We show by a finite exact calculation that the extra information survives in a trace moment, and then use the one-particle Gram fiber to prove generic uniqueness. The one-contact obstruction has a different source: the complete spectrum with site potentials determines a local spectral measure and hence the single-impurity bath seen at that site. In the enlarged two-particle experiment, the coefficient of an accessible trace polynomial gives the signed volume itself. We derive that coefficient in Section~\ref{sec:density}. None of the arguments requires time-dependent controls or separately variable hopping on individual edges.

\paragraph{Relation to earlier work.} Spin-orbit hopping with invariant on-site Hubbard interactions and gauge removal on a tree are familiar \cite{zhang}. Kenyon's self-dual determinant expansion relates one-particle spectra to cycle traces \cite[\S9]{kenyon}. Cheng proves that independently varying the edge weights in a one-particle connection Laplacian recovers the simple-cycle traces \cite[Prop.~2.1]{cheng}, also for scalar on-site terms affine in those weights \cite[Prop.~9.1]{cheng}. His parallel-path classification \cite[Lem.~6.7]{cheng} gives exactly the Gram matrix and its one- or two-orbit fiber used here. We derive the same Gram data with \emph{fixed} hoppings and variable site potentials. The question the one-particle classification leaves open is whether interactions distinguish its two orientations. Quaternion-valued almost-principal minors, used along with principal minors in matrix reconstruction \cite[\S6]{kp}, are not data of this experiment. Spin modes at one site always receive the same diagonal source. Principal-minor fibers with independent scalar diagonals have a different equivalence problem \cite{alahmadieh}. Gamble et al.\ compare two-particle propagators of different graphs \cite{gamble}. Smith gives indistinguishable graph pairs for interacting bosons with occupation-pattern penalties \cite{smith}. Neither experiment varies the site sources of a fixed labeled graph to identify unknown spin rotations. In impurity theory the hybridization function describes the bath coupled to a correlated site \cite{bulla,wong}. Our single-contact statement uses this observation at the level of complete finite-volume spectra, keeping also the bath eigenmodes invisible at the impurity. Spin-orbit sensitivity in two-impurity models is likewise established \cite{ivanov}; the issue here is identifying an entire gauge orbit.

\section{Model and one-particle data}\label{sec:model}
On a finite labeled simple graph $G=(V,E)$ let $\mathcal H=\bigoplus_{x\in V}\CC^2$. For real $v_x$ the Hermitian one-particle matrix $h=h(U;v)$ has diagonal blocks $v_x I_2$ and edge blocks $t_{xy}U_{xy}$, where $t_{xy}=t_{yx}>0$, $U_{xy}\in\SU(2)$ and $U_{yx}=U_{xy}^\dagger$. Other blocks vanish. The many-body operator in the $N$-particle sector $\wed^N\mathcal H$ is
\begin{equation}\label{eq:model}
 H_N(U;v,u)=\dd_N(h)+D(u),\qquad
 D(u)=\sum_xu_xd_x,\quad d_x=n_{x\uparrow}n_{x\downarrow}.
\end{equation}
Here $\dd_N$ is the sum of the one-body operator over the $N$ slots, restricted to the exterior power, and $n_{x\sigma}$ counts fermions of spin $\sigma$ at $x$. We write $n_x=n_{x\uparrow}+n_{x\downarrow}$. A contact is \emph{active} if its strength can be nonzero. A local change of frames $g_x\in\SU(2)$ acts by $U_{xy}\mapsto g_xU_{xy}g_y^\dagger$ and is an equivalence in all sectors. Graph relabeling is not part of the equivalence.

Exact spectra on any nonempty open set of the available controls determine the characteristic polynomial in the spectral variable and all those controls by polynomial identity. We may thus compare a coefficient, evaluate at a particular setting or take a detuning limit. This observation provides no stability estimate for experimental data. Our generic statements exclude a proper real-algebraic subset of the quaternion parameters and guarantee uniqueness against \emph{any} competitor.

On $K_{2,m}$ label the hubs $L,R$ and the arms $j=0,\ldots,m-1$. By rotating the arm frames one can put
\begin{equation}\label{eq:gauge}
 h_{Lj}=a_j I_2,\qquad h_{Rj}=b_j Q_j,\qquad
 Q_j=q_{j0}I_2+\imunit(q_{j1}\sigma_x+q_{j2}\sigma_y+q_{j3}\sigma_z).
\end{equation}
The $\sigma_\alpha$ are the usual Pauli matrices. The results below also hold for signed real nonzero $a_j,b_j$ with the signs fixed and known. Write $q_j=(q_{j0},q_{j1},q_{j2},q_{j3})$ as a row vector. Unit quaternions form $\SU(2)$ in this representation. For arbitrary real quaternions the inner product and norm are $\langle P,Q\rangle=\tfrac12\Re\tr(P^\dagger Q)$ and $|Q|^2=\det_\CC Q$. Define
\[
 G_{ij}=\langle Q_i,Q_j\rangle,\qquad
 \chi_{ijkl}=\det\begin{pmatrix}q_i\\q_j\\q_k\\q_l\end{pmatrix}.
\]

Figure~\ref{fig:fibers} shows the gauge-fixed graph and the ambiguity that remains after the Gram matrix has been measured.

\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{figures/gram-fibers.pdf}
\caption{\textbf{The graph and its missing sign.} Each intermediate site joins both hubs. In the gauge of \eqref{eq:gauge} the left links carry identity spin blocks and the right links carry the route rotations. At full rank the signs refer to the same ordered volume $\chi_{0123}$; reflection exchanges the two gauge orbits. At lower rank the volume is zero.}\label{fig:fibers}
\end{figure}

\begin{lemma}[Gauge and Gram fibers]\label{lem:fiber}
The remaining gauge freedom in \eqref{eq:gauge} is precisely a common $\SO(4)$ action on the $q_j$. Two configurations have the same $G$ if and only if a common $\Or(4)$ transformation relates them. The Gram fiber is one gauge orbit in ranks at most three and two in rank four. In rank four a representative of the other orbit is the configuration $Q^\dagger=(Q_j^\dagger)_j$.
\end{lemma}
\begin{proof}
We include the argument of \cite[Lem.~6.7]{cheng} in the present conventions. The identity links force $g_j=g_L$ at every arm. Left and right unit quaternion multiplication $Q\mapsto g_RQg_L^\dagger$ induces all proper orthogonal maps: for a proper rotation first undo the image of $1$ by a left unit, then realize the resulting rotation of the imaginary three-plane by unit-quaternion conjugation. For equal Gram matrices, the map taking one labeled family to the other is well defined on its span, since it preserves the squared norm of every real linear combination. It extends isometrically to $\RR^4$. When the span has codimension at least one we may reverse the action on an unused direction to make the extension proper. When it is all of $\RR^4$, the extension is unique. Dagger acts on the four coordinates by $(1,-1,-1,-1)$ on the diagonal and hence has determinant $-1$.
\end{proof}

\pagebreak[3]
\begin{proposition}\label{prop:gram}
The complete one-particle family is equivalent to $G$ for every fixed assignment of the nonzero $a_j,b_j$.
\end{proposition}
\begin{proof}
For real $z$ away from poles put $\zeta_j=z-v_j$, $S=\sum_j a_jb_j Q_j/\zeta_j$ and
\[
 A=z-v_L-\sum_j a_j^2/\zeta_j,\qquad B=z-v_R-\sum_j b_j^2/\zeta_j,\qquad
 \Delta=AB-|S|^2 .
\]
Eliminating the arms leaves $\left(\begin{smallmatrix} A I_2&-S^\dagger\\-S&B I_2\end{smallmatrix}\right)$ at the hubs. Its determinant is $\Delta^2$ by $SS^\dagger=|S|^2 I_2$. Thus the monic square root of $\det(z-h)$ is $P=(\prod_j \zeta_j)\Delta$. To see that this is a polynomial and identify its coefficients, set $\zeta_L=z-v_L$, $\zeta_R=z-v_R$. Then
\begin{align}
 P={}&\zeta_L\zeta_R\prod_j\zeta_j-\sum_i(\zeta_L b_i^2+\zeta_R a_i^2)\prod_{j\ne i}\zeta_j \notag\\
 &+\sum_{i<k}\big(a_i^2b_k^2+a_k^2b_i^2-2a_ib_ia_kb_kG_{ik}\big)
                  \prod_{j\notin\{i,k\}}\zeta_j .\label{eq:sqrt}
\end{align}
The coincident-index terms canceled. The monic sign fixes $P$ uniquely. The independent arm and hub potentials separate all the displayed monomials, and the known nonzero weights allow division to obtain each $G_{ik}$. Conversely \eqref{eq:sqrt} uses nothing else.
\end{proof}

\section{What the two-particle experiment measures}\label{sec:two}
Two particles can occupy the same site only as a spin singlet. This gives a direct relation between contact spectra and a one-body propagation norm on \emph{any} graph. Write $J_x:\CC^2\to\mathcal H$ for the inclusion at $x$, and use $(F)_{xy}=J_x^\dagger FJ_y$. Set $H_2^0=\dd_2(h)$ and $|\delta_x\rangle=e_{x\uparrow}\wedge e_{x\downarrow}$. Only in the two-particle sector is $d_x=|\delta_x\rangle\langle\delta_x|$.

\begin{proposition}[Recoverable pair resolvent]\label{prop:pair}
For every graph and every setting of $v$, the one- and two-particle data with all contacts determine every entry of
\[
 K_{xy}(E)=\langle\delta_x|(E-H_2^0)^{-1}|\delta_y\rangle
\]
and all the functions $t\mapsto |(e^{-th})_{xy}|^2$, $t\ge0$. Conversely $K$ and the free spectrum determine all two-particle contact spectra.
\end{proposition}
\begin{proof}
The exponential of a free lift acts as the exterior power of the one-body exponential. Its matrix element between the two displayed wedges is the determinant of the corresponding $2\times 2$ spin block. Real-coefficient functions of the quaternionic $h$ are quaternionic matrices. Hence for $E<\min\Spec H_2^0$ we obtain
\begin{equation}\label{eq:pairK}
 K_{xy}(E)=-\int_0^\infty e^{tE}\det[(e^{-th})_{xy}]\,dt
          =-\int_0^\infty e^{tE}|(e^{-th})_{xy}|^2\,dt\le 0 .
\end{equation}
All entries are real, and Hermiticity gives $K_{xy}=K_{yx}$. The free two-particle energies are sums of pairs of one-particle eigenvalues, with the Pauli multiplicities. The matrix determinant lemma gives the data polynomial
\begin{equation}\label{eq:finite}
 \frac{\det(E-H_2(U;v,u))}{\det(E-H_2^0)}
       =\det\bigl(I_{|V|}-K(E)\diag(u)\bigr).
\end{equation}
Its linear coefficient at $u_x$ is $-K_{xx}$. Its $u_xu_y$ coefficient for $x\ne y$ is $K_{xx}K_{yy}-K_{xy}^2$. The sign in \eqref{eq:pairK} selects the negative square root, including value zero. Equality on this real half-line suffices by rational continuation. The integrand in \eqref{eq:pairK} without its weight is a finite sum of exponentials, so uniqueness of its Laplace transform yields the stated norms. Conversely \eqref{eq:finite} gives every characteristic polynomial. This is an exact data equivalence and does not specify a stable inversion.
\end{proof}

\begin{lemma}[Reflection of a block norm]\label{lem:norm}
On $K_{2,m}$, for every fixed $v$ and every real $f$ on $\Spec h$, each number $|(f(h))_{xy}|^2$ is determined by $G$.
\end{lemma}
\begin{proof}
Using the hub Schur complement from Proposition~\ref{prop:gram} gives the hub block of the resolvent as $\Delta^{-1}\left(\begin{smallmatrix}BI_2&S^\dagger\\ S&AI_2\end{smallmatrix}\right)$. For arm blocks the block inverse gives
\begin{equation}\label{eq:rr}
 ((z-h)^{-1})_{ij}
 =\frac{\delta_{ij}}{\zeta_i}I_2+
 \frac{a_i a_j B I_2+b_i b_j A Q_i^\dagger Q_j
       +a_i b_j S^\dagger Q_j+b_i a_j Q_i^\dagger S}{\zeta_i \zeta_j \Delta}.
\end{equation}
Choose a real polynomial $P_f$ agreeing with $f$ on the distinct eigenvalues. Proposition~\ref{prop:gram} allows the same polynomial for both Gram partners. In the Laurent expansion $(z-h)^{-1}=\sum_{d\ge0}h^dz^{-d-1}$, take the coefficient of $z^{-d-1}$ with weight $[t^d]P_f(t)$ and sum. This real-linear operation yields $f(h)$ and avoids splitting poles when an eigenvalue coincides with an arm potential.

The scalar rational factors in \eqref{eq:rr} involve $G$ only. Applying this linear operation gives
\[
 F_{ij}=pI_2+qQ_i^\dagger Q_j+rX^\dagger Q_j+sQ_i^\dagger X,\qquad
 r=a_ib_j,\quad s=b_i a_j ,
\]
where $p,q$ are real Gram-dependent scalars, and $X$ is a real linear combination of the $Q_k$ with Gram-dependent coefficients. Crucially the two occurrences of $X$ agree: both come from $S/(\zeta_i\zeta_j\Delta)$. Write $g=\langle Q_i,Q_j\rangle$, $x=\langle Q_i,X\rangle$, $y=\langle Q_j,X\rangle$, and $b=|X|^2$. Direct expansion gives
\begin{align}
 |F_{ij}|^2={}&p^2+q^2+(r^2+s^2)b+2pqg+2pry+2psx \notag\\
 &+2qrx+2qsy+2rs(2xy-gb).\label{eq:norm}
\end{align}
For the last term the quaternion identity $XQ_i^\dagger X=2xX-bQ_i$ follows by multiplying $X^\dagger Q_i+Q_i^\dagger X=2xI_2$ on the left by $X$. Hence $\langle X^\dagger Q_j,Q_i^\dagger X\rangle=\frac12\Re\tr[Q_j^\dagger(2xX-bQ_i)]=2xy-gb$. This is where repetition of the \emph{same} $X$ removes the orientation. Every scalar in \eqref{eq:norm} is available from $G$.

For the remaining blocks, the hub diagonal is scalar and the off-diagonal hub block is a linear combination of $Q_j$ or their daggers. The hub-to-arm blocks of the resolvent are $(B a_j I_2+b_j S^\dagger Q_j)/(\zeta_j\Delta)$ and $(a_jS+A b_j Q_j)/(\zeta_j\Delta)$. After applying the same spectral operation their squared norms depend only on scalar products, as do their adjoints. This proves the claim for all pairs of sites.
\end{proof}

Take $f(\lambda)=e^{-t\lambda}$ in Lemma~\ref{lem:norm}. Equations~\eqref{eq:pairK} and \eqref{eq:finite} now give the first part of Theorem~\ref{th:main}: two connections with the same Gram matrix have the same two-fermion spectra for all contacts, at any strength or sign. Proposition~\ref{prop:gram} proves the converse for the combined data. The obstruction persists if some of the couplings are fixed or if their strengths are chosen after examining a static spectrum. It does not assert equality under a dynamical sequence of controls.

\section{One contact at all fillings}\label{sec:onecontact}
A different obstruction persists when arbitrarily many particles can be used but only one site is interacting in any experiment.
\begin{theorem}[Single-contact equivalence]\label{th:onecontact}
On any finite labeled graph in the model \eqref{eq:model}, suppose $h(v)$ and $h'(v)$ have equal one-particle spectra for all scalar site potentials. For every $x,v,u$ and $0\le N\le2|V|$,
\[
   \Spec\,[\dd_N(h(v))+u\,d_x]
   =\Spec\,[\dd_N(h'(v))+u\,d_x].
\]
Thus the family with one active contact, even if its position may be chosen anew for each measurement, is equivalent to the one-particle data.
\end{theorem}
\begin{proof}
Fix $v$ and $x$. For real $z$ outside the spectrum, the diagonal block of the resolvent is both Hermitian and quaternionic, so it is a real scalar matrix. The full determinant is positive there since the quaternionic Hermitian eigenvalues occur with even complex multiplicity (equivalently use the logarithmic derivative $D'/D$). Differentiating the determinant in the source that acts on the \emph{two} spin modes at $x$ gives
\[
 J_x^\dagger(z-h)^{-1}J_x
    =-\tfrac12\partial_{v_x}\log\det(z-h(v))\, I_2 .
\]
Thus $h$ and $h'$ have the same local spectral measure, including its scalar residues at each pole. In more detail, for their spectral projections at $\lambda$ one has
$J_x^\dagger E_\lambda J_x=J_x^\dagger E'_\lambda J_x=\alpha_\lambda I_2$. This remains true with $\alpha_\lambda=0$ when that eigenvalue is invisible from $x$.

For $\alpha_\lambda>0$, the assignment $E_\lambda J_x s\mapsto E'_\lambda J_x s$ preserves inner products for $s\in\CC^2$. Extend it unitarily between the entire $\lambda$-eigenspaces. They have the same dimension by equality of the full spectra. When $\alpha_\lambda=0$, choose any unitary between those eigenspaces. Taking the orthogonal direct sum gives a unitary $W$ satisfying $Wh=h'W$ and
$WJ_x=\sum_\lambda E'_\lambda J_x=J_x$. Its Fock lift fixes both spin orbitals at $x$ and commutes with $d_x$. Restriction to each exterior power proves the spectral equality. The reverse information implication holds because the family contains $N=1$.
\end{proof}
The full spectrum was used to place the modes orthogonal to the local bath channels, not just to match local correlation functions. $W$ need not be sitewise gauge, or even the same unitary at different values of $v$ or at different contact sites. In particular the proof does not supply a unitary fixing two prescribed sites at once.

\section{Three fermions and two contact sites}\label{sec:cert}
The remaining question with contact interactions is whether the two orientations can actually be distinguished. A finite computation suffices because at full rank there are just two gauge orbits in each Gram fiber. We give the witness and the recurrence so that all finite assertions here can be reproduced with integer arithmetic.

Use the ordered sites $(L,R,0,1,2,3)$ and all $a_j=b_j=1$. Fix
\begin{equation}\label{eq:witness}
 Q_0=I_2,\quad Q_1=(3I_2+4\imunit\sigma_x)/5,\quad
 Q_2=(5I_2+12\imunit\sigma_y)/13,\quad Q_3=(8I_2+15\imunit\sigma_z)/17 .
\end{equation}
The oriented volume is $720/1105=144/221$. Take $v=(0,1,2,3,5,7)$. Map $\mathbb Z[\imunit,1/1105]$ to $\FF_p$, $p=65537$, by $\imunit\mapsto 256$ so that $256^2=-1$ in $\FF_p$. The reverse link is formed by the quaternion adjugate \emph{before} or equivalently after reduction, not by complex conjugation of a field element. For all six contacts $u=(1,2,3,4,5,6)$ the trace of $H_3^{17}$ reduces to $13338$ for $Q$ and $6966$ for $Q^\dagger$. Subtracting the original trace from the partner trace gives $59165\bmod p$. A nonzero residue proves that the original spectra differ. A zero residue at an earlier power would not prove equality over the rationals.

\paragraph{Matrix construction.}
Index the orbitals by $2s,2s+1$ with $s=0,\ldots,5$ in the stated site order. In the wedge basis of increasing $N$-subsets $B$, assemble each column by removing $b\in B$ in position $j$ (starting at zero), then inserting any $a\notin B\setminus\{b\}$ at its sorted position $k$ (including $a=b$). Add $(-1)^{j+k} h_{ab}$ at the resulting subset. Add on the diagonal $\sum_{s:\{2s,2s+1\}\subset B}u_s$. Thus $\dim H_3=220$, and $\dim H_2=66$. For $M=H_3\bmod p$, initialize $Y_0=I_{220}$ and compute $Y_{n+1}=M Y_n\bmod p$. Figure~\ref{fig:contacts} reports $\tr Y_n(Q^\dagger)-\tr Y_n(Q)$ modulo $p$ with only the two indicated contacts present. For numerical site indices $s,t$, set $u_s=s+1$ and $u_t=t+1$. In particular the hub-pair entry comes from traces $15539$ and $22529$, in original and partner order respectively. Each unreduced dense dot product of reduced entries is at most $220\cdot65536^2<10^{12}$.

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{figures/contact-atlas.pdf}
\caption{\textbf{The fifteen two-site witnesses at uniform hopping.} Select one named site from the row and one from the column. The entry is the partner-minus-original residue at the indicated power for \eqref{eq:witness}. Labels $0,1,2,3$ denote the arms, not the numerical site indices used to assign contact strengths. A bar below an entry marks power 19; unmarked entries use power 18. These certificates do not assert minimality over other control settings.}\label{fig:contacts}
\end{figure}

\paragraph{From a witness to reconstruction.}
For a fixed pair of sites and the listed power the difference of trace moments is a real polynomial in the quaternion coordinates. By \eqref{eq:witness} and its certificate, it is not identically zero on $(S^3)^4$. Outside its zero locus, this single three-particle setting rules out the reflected orbit; the two contact strengths can remain fixed at the displayed values. By Lemma~\ref{lem:fiber} and Proposition~\ref{prop:gram} there are no other competitors. In fact the same witness works for all fifteen pairs, so the union of their exceptional sets and the rank-deficient locus is still a proper real-algebraic set. At lower rank the one-particle family already suffices. Theorem~\ref{th:onecontact} and Lemma~\ref{lem:norm} give the separate lower bounds on contact support and particle count at full rank. This proves the second assertion of Theorem~\ref{th:main}. Constant uniform amplitudes $t>0$ reduce to unit amplitudes by rescaling all energies and source values by $t$.

\paragraph{Interaction degree is not contact support.}
In the setting of \eqref{eq:witness} with all six contacts, split the Hamiltonian into hopping, contact and site parts and formally grade its words by their three occurrence counts. One may propagate coefficient matrices for specified counts by summing the matrix multiplications for the possible first letters. At power $17$, within contact and site degrees at most six each, the nonzero partner-minus-original residues were
\[
\begin{array}{c|rrrr}
(\text{hop},\text{contact},\text{site})&(12,3,2)&(10,3,4)&(12,4,1)&(10,4,3)\\
\hline
\text{residue}&12354&33867&18650&59831
\end{array}
\]
The two cubic terms sum to $46221$ and the quartic terms sum to $12944$ modulo $p$. A separate expansion scaling the contacts alone gives precisely these cubic and quartic residues. In particular a cubic response exists at the selected point. This says neither that three distinct sites must be involved nor that a universal shortest interaction word has been identified. Figure~\ref{fig:contacts} gives a support test independent of such an interpretation.

\section{Orientation from a two-body density source}\label{sec:density}
We now change the experiment. Choose one unordered pair of different arms $\{i,j\}$ and permit a control $wB_{ij}$ with $B_{ij}=n_i n_j$. These sites are not adjacent. The new control acts when the two fermions occupy the specified different sites, whereas $D(u)$ acts when they coincide. Differences of the original spectra with respect to $v_i,v_j$ do not install $B_{ij}$ as a Hamiltonian term.

Let $T_Q$ be the two-particle lift of the hopping matrix with zero site potentials; put $V(v)=\sum_xv_x n_x$. For an ordering $(i,j,k,l)$ of the four arms define $A_*=\prod_{r=0}^3a_rb_r$. Use ordinary coefficient extraction, without factorials, to define
\begin{equation}\label{eq:C}
 C_{ij}(Q;u,v)=[\eta w\lambda^2]\,
 \Tr_{\wedge^2\mathcal H}\bigl(T_Q+\eta D(u)+wB_{ij}+\lambda V(v)\bigr)^{12}.
\end{equation}
All the scalar parameters on the right are available in this enlarged model. The coefficient is determined by static spectra since each trace power is the sum of the corresponding powers of the energy eigenvalues.

\begin{theorem}[Oriented density response]\label{th:identity}
For arbitrary nonzero real edge amplitudes and all source directions,
\begin{align}
 &C_{ij}(Q^\dagger;u,v)-C_{ij}(Q;u,v)\notag\\
 &\hspace{9mm}=-1632\, A_*\,\chi_{ijkl}\,
              (u_L-u_R)(v_i-v_j)(v_k-v_l).
 \label{eq:odd}
\end{align}
\end{theorem}
\begin{proof}
Every selected word in \eqref{eq:C} contains eight hops, one contact, one pair-density factor and two site factors. Regard the eight individual edge weights as commuting indeterminates. Each amplitude coefficient of the trace is invariant under sitewise changes of spin frame: these changes commute with the three types of scalar factors, and preserve the corresponding edge operators up to conjugation.

Suppose that a particular amplitude monomial uses no hop across at least one edge incident to an arm $r$. To study just that coefficient set the weight of the missing edge to zero. The remaining edge at $r$, if present, is a leaf edge. Rotating only the arm frame gauges off its spin matrix. Thus the amplitude coefficient is independent of $q_r$. The other three vectors span a subspace of dimension at most three. By the extension argument of Lemma~\ref{lem:fiber}, simultaneous reflection on those three vectors can be realized by a proper rotation. The resulting coefficient contributes zero to the partner-minus-original difference. Therefore a surviving term must use each of the eight edges at least once. Since it has just eight hops, every edge is used exactly once, yielding $A_*$. Each $Q_r$ or $Q_r^\dagger$ then occurs linearly, so the remaining odd coefficient is a multilinear form in four real vectors.

This form changes by $\det O$ under each $O\in\Or(4)$: both terms are invariant under every proper rotation, and interchanging the reflection partners negates their difference. The only such multilinear form is a multiple of the determinant. Indeed in an orthonormal basis a sign reversal on any coordinate axis forces its basis index to occur an odd number of times in any nonzero component; with four slots each index occurs once. Axis permutations then fix the other components from the oriented basis value with the permutation signs. Multilinearity extends this argument from unit basis vectors to all vectors. The difference is consequently $A_*\chi_{ijkl}P(u,v)$, where $P$ is linear in $u$ and homogeneous quadratic in $v$.

We may determine $P$ at unit amplitudes because the amplitude dependence has already been fixed. Interchanging $i,j$ leaves $B_{ij}$ unchanged but reverses the order of the determinant, so $P$ changes sign on this simultaneous interchange of site sources. The same holds for the interchange of $k,l$. Interchanging the hubs has a different effect. It takes the left-hub links to $Q_r$ and the right-hub links to $I_2$. Restoring the gauge \eqref{eq:gauge} at each arm takes the right-hub links to $Q_r^\dagger$. Thus it interchanges the two traces and $P$ is also odd under interchange of the hub sources. In coordinates consisting of pair sums and differences, every monomial in $P$ must contain a difference from each of the three disjoint pairs of sites. The degrees are one in $u$ and two in $v$. Hence the three factors must be one contact difference and two potential differences, one from each pair:
\begin{align}
 P={}& c_A(u_L-u_R)(v_i-v_j)(v_k-v_l)\notag\\
    &+c_B(u_i-u_j)(v_L-v_R)(v_k-v_l)\notag\\
    &+c_C(u_k-u_l)(v_L-v_R)(v_i-v_j).\label{eq:constants}
\end{align}

It remains to evaluate three constants, not to fit a polynomial at randomly selected parameters. Take $(i,j,k,l)=(0,1,2,3)$ and $(Q_0,Q_1,Q_2,Q_3)=(I_2,\imunit\sigma_x,\imunit\sigma_y,\imunit\sigma_z)$, so the determinant is one. The following entries use Gaussian-integer arithmetic. To keep site vectors legible let $e_s$ denote the unit vector at the named site, with $e_0,e_1,e_2,e_3$ denoting \emph{arm} sites.
\begin{center}
\small
\begin{tabular}{ccccrrr}
\toprule
 & $u$ & $v$ & \phantom{x} & $C_{01}(Q)$ & $C_{01}(Q^\dagger)$ & Difference\\
\midrule
$A$ & $e_L$ & $e_0+e_2$ && 2\,018\,784 & 2\,017\,152 & $-1632$\\
$B$ & $e_0$ & $e_L+e_2$ && 472\,608 & 472\,608 & 0\\
$C$ & $e_2$ & $e_L+e_0$ && 103\,680 & 103\,680 & 0\\
\bottomrule
\end{tabular}
\end{center}

Here is a reproducible finite recurrence for the entries. Form the hopping lift using the ordered-subset rule of Section~\ref{sec:cert} and zero diagonal one-body sources. For a two-subset $B$ put $m_s=|B\cap\{2s,2s+1\}|$ in numerical site indices. The other three matrices are diagonal, with entries $\sum_s u_s\mathbf{1}_{m_s=2}$, $m_i m_j$ (using the chosen arm sites), and $\sum_s v_s m_s$. In that order write the four matrices as $X_1=T_Q$, $X_2=D(u)$, $X_3=B_{ij}$ and $X_4=V(v)$. Let $\varepsilon_r$ be the $r$th unit multi-index. For $0\le\alpha\le(8,1,1,2)$ in increasing total degree compute
\begin{equation}\label{eq:rec}
 Z_{\boldsymbol0}=I_{66},\qquad
 Z_\alpha=\sum_{r:\,\alpha_r>0} X_r Z_{\alpha-\varepsilon_r}.
\end{equation}
Take the trace of $Z_{(8,1,1,2)}$. Splitting real and imaginary entries gives ordinary integer matrix additions and products. The recurrence sums the words according to their first letter, which proves it computes the coefficient with exactly the normalization in \eqref{eq:C}. In these three evaluations the hopping row-sum norm is at most eight. The contact and pair factors have norm at most one and the site factor has norm at most two. There are $12!/(8!\,2!)=5940$ words; each prefix count is no greater since distinct partial words can be extended using the same fixed suffix. The resulting absolute-entry bound $5940\cdot8^8\cdot4$ and its multiple by $66$ for the trace both fit in signed 64-bit arithmetic. In particular the two zeros in the table are exact integer zeros. These evaluations select $c_A,c_B,c_C$ separately in \eqref{eq:constants}. An independent evaluation uses trace cyclicity. In each row $u=e_s$, so moving the unique contact to the first position reduces the same coefficient to
\[
12[w\lambda^2]\,\langle\delta_s|(T_Q+wB_{01}+\lambda V(v))^{11}|\delta_s\rangle .
\]
Propagating the one starting vector with integer real and imaginary components reproduces all six entries. This proves \eqref{eq:odd} in the stated domain.
\end{proof}

\paragraph{Reading the orientation.}
Let $S_*=(u_L-u_R)(v_i-v_j)(v_k-v_l)$. From $G$ alone realize any one set of quaternion vectors, compute \eqref{eq:C} at that realization and at its reflection, and take their mean $F_{\mathrm{even}}$. Lemma~\ref{lem:fiber} shows that this mean does not depend on the realization. Equation~\eqref{eq:odd} gives
\begin{equation}\label{eq:read}
 \chi_{ijkl}=\frac{C_{\mathrm{observed}}-F_{\mathrm{even}}}
                         {816 A_* S_*},\qquad A_* S_*\ne0.
\end{equation}
With $u=e_L$, the two required arm differences can be chosen nonzero, with no other on-site contact active. At rank four this recovers which Gram orbit occurred; at smaller rank the Gram data identify the orbit without \eqref{eq:read}. This proves the final assertion of Theorem~\ref{th:main}. The orientation is a real gauge invariant, not a time-reversal-odd spin observable.

\section{Additional arms, controls and limitations}\label{sec:more}
\begin{corollary}\label{cor:more}
For $K_{2,m}$, $m\ge4$, the one- and two-fermion contact data are again equivalent to the Gram matrix at all fixed nonzero amplitudes. At uniform hopping the three-fermion upper bound with any predetermined contact pair holds generically. In the enlarged model at arbitrary fixed nonzero amplitudes, a fixed arm density pair suffices at rank four whenever its two quaternion vectors are independent. If any arm pair can be chosen, every connection is determined.
\end{corollary}
\begin{proof}
Sections~\ref{sec:model} and \ref{sec:two} did not use $m=4$. To use a prescribed contact pair in the three-particle test, keep an ordered quartet that includes every arm on which one of these contacts lies. Send the other arm potentials to $M\to+\infty$, with no contacts there. In the $N$-particle sector let $\mathcal P$ consist of states occupying no deleted arm. In the orthogonal complement the penalty is at least $M$ and all other terms have bounded norm. The $\mathcal P$ diagonal block is exactly the retained four-arm Hamiltonian. For bounded spectral parameter away from the four-arm spectrum its Schur-complement correction is $O(M^{-1})$. Equivalently, block elimination and the spectral gap imply that precisely $\dim\mathcal P$ eigenvalues stay finite and converge with multiplicities to the retained spectrum. Equality of all full spectral families would imply equality after this limit. The selected ordered quartet is generically full rank and outside its proper algebraic certificate exceptional set, since the other $m-4$ arm vectors may be chosen freely. Its orientation distinguishes the two \emph{global} Gram orbits.

For the enlarged experiment a fixed independent pair can be extended by two further labeled vectors to a basis at rank four. Detuning to this quartet leaves the chosen density interaction and hub contact intact, so \eqref{eq:odd} distinguishes the global orientations. With a free choice of density pair choose one in a basis; in lower rank use only the Gram data. The claim for one fixed pair includes the generic case but asserts nothing additional about rank-four configurations in which that pair is dependent.
\end{proof}
On four arms, for each prescribed pair, evaluate its contact-only separation polynomial at the rational witness connection but leave the weights free. The resulting weight polynomial is nonzero at unit weights. The product over the fifteen pairs is therefore nonzero there. At any weights off its zero set, each pair separates generic connections; no uniformity at exceptional weights follows. This conclusion concerns \emph{generic} weights. It does not give contact-only separation for every prescribed assignment. Equation~\eqref{eq:odd}, which does cover each assignment, uses a different operator.

\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{figures/nonuniform-trials.pdf}
\caption{\textbf{Reflection partners at nonuniform hopping.} For each recorded trial, the ordinate is $\max_k |E_k(Q)-E_k(Q^\dagger)|$ for the sorted eigenvalues with all six contacts enabled. The two-particle circles are floating-point residuals: their exact value is zero by Theorem~\ref{th:main}. The three-particle triangles are numerical observations, not a guarantee for every fixed hopping assignment.}\label{fig:trials}
\end{figure}

\paragraph{Finite diagnostics.}
Several checks help distinguish the exact implications from apparent numerical thresholds. In 24 nonuniform four-arm tests (Figure~\ref{fig:trials}) the largest discrepancy between the sorted two-particle spectra of reflection partners was below $2.14\cdot10^{-14}$. Their three-particle discrepancies ranged from $2.81\cdot10^{-4}$ to $2.58\cdot10^{-2}$ (rounded bounds). These samples illustrate the obstruction but cannot settle all fixed amplitude fibers. Independent exterior lifts and a symbolic quaternion expansion reproduce \eqref{eq:norm} and the integer moment inputs. Eighteen rational quaternion settings with nonuniform integer weights tested \eqref{eq:odd} modulo $65537$, covering all six arm pairs. Thirteen differences were nonzero and five were zero. At the rational witness, adding one density term of strength one with no contacts gave no nonzero reduced difference through moment 24 for any of the fifteen site pairs. With all contacts present, the first nonzero residues occurred at power 12 for the six arm--arm pairs and at power 13 for the eight hub--arm pairs. For the hub--hub density pair there was no nonzero residue through power 24. A zero modulo one prime is not an equality proof. The general identity follows from the symmetry reduction and the exact Gaussian-integer table, not from the scans. For a different diagnostic, constructing the single-site unitary numerically at each of the six sites of \eqref{eq:witness} gives unitarity, site-fixing and intertwining residuals below $10^{-13}$; Theorem~\ref{th:onecontact} needs none of these estimates.

The distinction between a static spectrum and a scalar correlation can be seen in a separate numerical control on $K_4$. At selected non-gauge-equivalent link settings, two hundred scalar-potential trials agreed in their one-body spectra to $1.5\cdot10^{-14}$, while a free equal-time intersite density correlation at one fixed setting differed by about $1.94\cdot10^{-3}$. For the same pair of connections the two-particle spectra split by $0.0430$ at a uniform on-site contact of strength one. On a five-site graph of two joined triangles, changing the angle between loop axes gave a two-particle split of $0.00813$ at one setting. These are finite controls, not exact all-source isospectrality theorems. On two or three triangles sharing a vertex, inverting a single loop was already visible in two-particle spectra at the tested settings. A half-turn about a common perpendicular sends both axes of a two-loop configuration to their negatives, so simultaneous inversion in that test is gauge. In the three-loop test, simultaneous inversion gave a two-particle discrepancy below $2.1\cdot10^{-14}$ and a three-particle discrepancy above $5.3\cdot10^{-3}$. These checks do not transfer the banana-graph proof to graphs with another arrangement of loops.

\paragraph{The arbitrary graph problem.}
After gauge fixing along a spanning tree, the remaining loop quaternions $W_a=w_aI_2+\imunit\mathbf{x}_a\cdot\boldsymbol{\sigma}$ are subject to common conjugation. In these coordinates the scalar parts, vector Gram matrix and oriented triple products specify the orbit. Short trace words supply related invariant coordinates \cite[Remark 2.2]{brown}. The unresolved step is extracting the oriented triple products from contact-only spectra on arbitrary graphs at every fixed hopping assignment. The three-particle contact subspace carries a spectator spinor, but its existence alone does not separate individual loop words. Different collision paths may have the same potential weights, for example because the configuration energies $2v_i+v_j+u_i$ are not independent controls. Detuning vertices does not remove chosen edges independently. Neither an all-graph particle bound, a finite-precision reconstruction guarantee nor a graph-size-independent bound on useful moment order follows here.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 assisted with mathematical derivations, literature analysis, figures, and manuscript preparation. Gemini Neon provided an independent manuscript critique. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}